\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\usepackage{tikz}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Symmetry Is the Only Constraint on Lebesgue Spectral Multiplicity for Smooth Volume-Preserving Maps of the 3-Torus},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ee}{\mathrm e}

\title[Symmetry and Lebesgue multiplicity]{Symmetry Is the Only Constraint on Lebesgue Spectral Multiplicity for Smooth Volume-Preserving Maps of the~3-Torus}
\author{Dave Goel}
\subjclass[2020]{Primary 37A30; Secondary 37A25, 37C40, 47A35}
\keywords{spectral multiplicity, Lebesgue spectrum, Koopman operator, volume-preserving diffeomorphism, mixing, three-torus}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25738830}{December 29, 2026, 05:00 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/SWNMG.MMNVV}{mathpreprints.org/SWNMG.MMNVV}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
A volume-preserving map acts on square-integrable functions by composition. The spectral theorem describes this action by a class of measures on the circle of frequencies and by a multiplicity function, which says how many independent copies of each frequency occur. Complex conjugation forces the multiplicity function to be symmetric under $z\mapsto-z$. We prove that for Lebesgue spectrum this is the only restriction, even for smooth maps. For every measurable function $m$ on the circle with values in $\{1,2,\ldots,\infty\}$ and $m(z)=m(-z)$ almost everywhere, there is a smooth volume-preserving diffeomorphism of the three-torus whose action on all functions of mean zero has Lebesgue maximal spectral type and multiplicity function $m$. All these maps are mixing. For example, the multiplicity can be two on a symmetric nowhere dense set of positive measure and one everywhere else. The construction extends the smooth map with simple Lebesgue spectrum found by OpenAI in September 2026, which is the case $m=1$. It builds several mutually orthogonal cyclic subspaces at the same time, gives each of them a prescribed measurable set of frequencies, and makes their sum fill the whole mean-zero space.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/SWNMG.MMNVV}{mathpreprints.org/SWNMG.MMNVV} and \href{https://github.com/david44hello/paper_lebesgue_spectral_multiplicity/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-29, 05:00 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25738830}{doi:10.5281/zenodo.25738830} (latest \href{https://doi.org/10.5281/zenodo.25738829}{25738829}) \textperiodcentered{} \href{https://github.com/david44hello/paper_lebesgue_spectral_multiplicity/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_lebesgue_spectral_multiplicity/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

Write $\T=\mathbb R/\Z$ and $\ee(z)=\exp(2\pi iz)$, and use Lebesgue probability measure $dz$ on $\T$ and normalized volume on $\T^3$. Let $T$ be a volume-preserving diffeomorphism of $\T^3$. Its Koopman operator $U_Th=h\circ T$ is unitary on the space $L^2_0(\T^3)$ of complex square-integrable functions with integral zero. By the spectral theorem two objects determine this operator up to unitary equivalence. The first is a class of measures on the circle of frequencies, the maximal spectral type. The second is a measurable function with values in $\{1,2,\ldots,\infty\}$, the multiplicity function. It says how many independent copies of the frequency $z$ occur.

In this paper the maximal spectral type is that of Lebesgue measure. Then a multiplicity function $m$ is defined up to sets of Lebesgue measure zero, and it is convenient to describe it by the sets
\[
 E_j=\{z\in\T:m(z)\ge j\},\qquad j=1,2,\ldots
\]
Thus $m(z)$ is the number of sets $E_j$ that contain $z$ (Figure~\ref{fig:sets}). The operator $U_T$ on $L^2_0(\T^3)$ has Lebesgue maximal spectral type and multiplicity function $m$ if it is unitarily equivalent to multiplication by $\ee(z)$ on the orthogonal sum of the spaces $L^2(E_j,dz)$. Since $T$ acts on real functions, complex conjugation commutes with $U_T$. It turns the frequency $z$ into $-z$, so $m(z)=m(-z)$ almost everywhere. We prove that there is no other restriction.

\begin{theorem}\label{main}
Let $m:\T\to\{1,2,\ldots,\infty\}$ be measurable with $m(z)=m(-z)$ for almost every $z$. There is a $C^\infty$ diffeomorphism $T$ of $\T^3$ that preserves volume and has the following property. On the complex space $L^2_0(\T^3)$ the operator $U_Th=h\circ T$ is unitarily equivalent to multiplication by $\ee(z)$ on
\[
 \bigoplus_{j\ge1} L^2(E_j,dz),\qquad E_j=\{z\in\T:m(z)\ge j\}.
\]
In particular $T$ is mixing.
\end{theorem}

Here mixing has its ordinary meaning, $\int (f\circ T^n)\,g\to\int f\int g$ as $n\to\infty$ for all $f,g\in L^2(\T^3)$. No regularity of $m$ is needed. The sets $E_2,E_3,\ldots$ may have empty interior and complicated boundaries, and $m$ may be unbounded or infinite on a set of positive measure. For instance, $m$ can be two on a symmetric nowhere dense set of positive measure and one elsewhere.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=11cm,y=0.62cm]
  \fill[slatenavy] (-0.5,0) rectangle (0.5,0.5);
  \foreach \xa/\xb in {0.1250/0.1582,0.1621/0.1953,0.2109/0.2441,0.2480/0.2812,0.3438/0.3770,0.3809/0.4141,0.4297/0.4629,0.4668/0.5000}
    {\fill[blue!60!black] (\xa,1) rectangle (\xb,1.5); \fill[blue!60!black] (-\xa,1) rectangle (-\xb,1.5);}
  \foreach \xa/\xb in {0.2109/0.2441,0.2480/0.2812,0.3438/0.3770,0.3809/0.4141}
    {\fill[orange!80!black] (\xa,2) rectangle (\xb,2.5); \fill[orange!80!black] (-\xa,2) rectangle (-\xb,2.5);}
  \draw[->] (-0.53,-0.45)--(0.55,-0.45) node[right,font=\footnotesize] {$z$};
  \draw (-0.5,-0.45)--(-0.5,-0.62) node[below,font=\footnotesize] {$-\frac12$};
  \draw (0,-0.45)--(0,-0.62) node[below,font=\footnotesize] {$0$};
  \draw (0.5,-0.45)--(0.5,-0.62) node[below,font=\footnotesize] {$\frac12$};
  \node[left,font=\footnotesize] at (-0.53,0.25) {$E_1$};
  \node[left,font=\footnotesize] at (-0.53,1.25) {$E_2$};
  \node[left,font=\footnotesize] at (-0.53,2.25) {$E_3$};
\end{tikzpicture}
\caption{A multiplicity function that Theorem~\ref{main} realizes. The circle of frequencies is drawn as the interval from $-\frac12$ to $\frac12$. The set $E_1$ is the whole circle. The set $E_2$ is a symmetric nowhere dense set of measure one half; the picture shows the fourth step of its construction. The set $E_3$ is a symmetric part of $E_2$. The multiplicity $m(z)$ is the number of bars above $z$, here one, two or three.}\label{fig:sets}
\end{figure}

\begin{table}[t]
\centering\small
\caption{What is prescribed, and for which systems. All transformations in the table are mixing.}\label{tab:known}
\begin{tabular}{@{}llll@{}}
\toprule
 & Transformation & Spectral type & Multiplicity function $m$\\
\midrule
OpenAI \cite{O} & smooth map of $\T^3$ & Lebesgue & $m=1$; its $k$-th power has $m=k$\\
Blanchi \cite{B} & probability-preserving map & singular & every nonempty set of values\\
Theorem~\ref{main} & smooth map of $\T^3$ & Lebesgue & every symmetric measurable function\\
\bottomrule
\end{tabular}
\end{table}

\subsection{What was known}

Banach's problem on simple Lebesgue spectrum, in its probability-preserving form, asks for a transformation of a probability space with Lebesgue spectrum of multiplicity one on the functions of mean zero. Mathew and Nadkarni \cite{MN} constructed a transformation whose spectrum has a Lebesgue component of multiplicity two. OpenAI \cite{O} solved the probability-preserving form of the problem, with a smooth map. The map constructed there is a volume-preserving diffeomorphism of $\T^3$, and it is the case $m=1$ of Theorem~\ref{main}. The $k$-th power of this map has Lebesgue spectrum of constant multiplicity $k$, because $z\mapsto kz$ is $k$-to-one on $\T$. So every finite constant follows as well. The constant $m=\infty$ is the classical countable Lebesgue spectrum, which every ergodic group automorphism of $\T^3$ has, that is, every ergodic map induced by an integer matrix of determinant $\pm1$.

A different question asks only for the set of values of the multiplicity function. Blanchi \cite{B} proves that every nonempty subset of $\{1,2,\ldots\}\cup\{\infty\}$ is the set of values for some mixing transformation with singular spectrum. That theorem does not say at which frequencies each value is taken. Here the maximal spectral type is Lebesgue, the map is smooth, and we prescribe the function $m$ itself, at almost every frequency.

The theorem is about Lebesgue type, single maps and the three-torus. We do not prescribe the multiplicity together with another maximal spectral type, absolutely continuous or singular, and we make no statement about flows, surfaces or real analytic maps.

\subsection{What is new in the proof}

In \cite{O} the map is a limit of explicit twists of $\T^3$, and one vector is adjusted at each stage until its translates approximate a given test function. We build mutually orthogonal cyclic spaces, one finite family at a time. The $j$-th generator should have spectral density $\ind_{E_j}$, and the family together should approximate the test function. Two issues arise.
\begin{enumerate}[leftmargin=2em,label=(\alph*)]
\item \emph{Several generators at once.} The construction multiplies the spectral densities of the pieces of a vector by small oscillating factors, the signals, so that a function of the frequency can tell the pieces apart. Each piece carries a constant, its tag. The loss of density stays small when the signals are centered, that is, when they encode the difference between the tag and the mean tag at the given frequency. One common mean for the pieces of all generators would cost too much of the density of each single generator. We use a separate mean for each generator, and the same sequence of frequencies for all of them.
\item \emph{Rough supports.} Projection onto the frequencies in a measurable set $E_j$ can destroy the approximation of a test function, even when it changes the generator by little, because the approximation may use large multipliers. We give all large multipliers to the first generator, whose set $E_1$ is the whole circle. For the other generators we remove the corresponding pieces, which can only decrease their spectral measure, and we keep track of the mass outside $E_j$.
\end{enumerate}
New generators are added at unused angular indices after every stage. This is how infinite multiplicity arises.

\subsection{What we take from OpenAI's paper}

The analytic construction is that of \cite{O}, and we use it throughout. From \cite[\S\S2--3]{O} we take the calculus of twists and packets, the smooth passages between twists, and the small signals in the spectral densities. From \cite[\S4]{O} we take the finite prediction argument, which we carry out for several rows at once in Lemma~\ref{blocks}. From \cite[\S5]{O} we take the flat vectors, the preparation of a test function, the separation of angular indices, the normalization on the set of positive density \cite[(5.6)--(5.7)]{O}, and the passage to a smooth limit \cite[(5.8)]{O}. The main tools are stated in Section~\ref{sub:tools}.

\section{The finite construction}\label{sec:finite}

\subsection{Twists, packets and colors}
We use the notation of \cite[\S2]{O}. All norms of vectors are taken in the fixed space $L^2(\T^3)$ of the original coordinates, also when the coordinates change. We write $|E|$ for the Lebesgue measure of a set $E\subset\T$. An intermediate map is, in suitable smooth volume-preserving coordinates $(\theta,u,a)$ of $\T^3$, a \emph{twist}
\[
 S(\theta,u,a)=(\theta+\phi(u),u,a)
\]
with $\phi$ smooth, real and periodic, and $\phi'>0$ on an open arc $I\subset\T$, the \emph{good arc}. A \emph{packet} is a function $A(u,a)\ee(l\theta)$ with angular index $0\ne l\in\Z$ and smooth coefficient $A$ of compact support in $I\times\T$; its \emph{modulus} is $|A|$. A \emph{color} is a finite sum of packets.

Packets with different angular indices, or with disjoint coefficient supports at the same index, have orthogonal translates of every order. Each packet has a spectral density. It is given by pushing $|A|^2\,du\,da$ forward through $(u,a)\mapsto l\phi(u)\bmod1$. A function of the operator, that is a spectral multiplier, acts on the coefficient by evaluation at $l\phi(u)\bmod 1$. These facts also hold for $L^2$ coefficients with this support. Write $p_F$ for the spectral density of a vector $F$. At a fixed twist \cite[(2.4)]{O}
\begin{equation}\label{eq:density}
 \|p_F-p_G\|_1\le(\|F\|_2+\|G\|_2)\,\|F-G\|_2 ,
\end{equation}
and for nonnegative integrable $f,g$ on $\T$
\begin{equation}\label{eq:roots}
 \big\|\sqrt f-\sqrt g\,\big\|_2^2\le\|f-g\|_1 .
\end{equation}

\subsection{Passages and three tools}\label{sub:tools}
A \emph{passage} \cite[Lemma 2.1]{O} replaces a twist by a nearby one as follows. Choose first an integer $c>0$ so large that the bands $l(c+\phi(\T))$ for the different indices $l$ in use are disjoint and avoid zero. Then choose a smooth real function $J$ on $\T$ with $J'>0$ on the new good arc, and last a large integer $N$. The new coordinates are $(u,a,\theta-H(u))$, where $H'=N(c+\phi+\Delta)$. The constant $\Delta$ satisfies $|\Delta|\le1/N$ and is chosen such that $N\int_\T(c+\phi+\Delta)\,du$ is an integer, so that $H$ is well defined as a map from $\T$ to $\T$. In these coordinates the new map is the twist with speed $1/N+J(a)/N^2$. After a cutoff, a packet with index $l$ is replaced by a finite sum of retained packets whose indices, divided by $N$, lie close to the values $l(c+\phi(u))$ on its support. After a passage we write $(\theta,u,a)$ again for the new coordinates. We use passages through the first two of the following tools.
\begin{enumerate}[leftmargin=2em,label=(\roman*)]
\item \emph{Neutral passage} \cite[Lemma 2.4 and Remark 2.5]{O}. Take finitely many lists of smooth packets such that, within each list, packets with the same angular index have disjoint coefficient supports. Nothing is required between different lists. A twist can be replaced by another twist, in new volume-preserving coordinates, whose good arc has arbitrarily small complement, such that the map and its inverse are arbitrarily close to the old ones in the smooth topology. All lists are carried along with arbitrarily small error in $L^2$. The density of each color changes by arbitrarily little in $L^1$, disjoint index sets stay disjoint, and the new moduli do not depend on the new coordinate $a$.
\item \emph{Signals} \cite[Lemmas 3.1 and 3.2]{O}. Let $d$ be a smooth function with compact support in $\mathbb R\setminus\{0\}$ and $d(-x)=\overline{d(x)}$, and fix a compact band in $\mathbb R\setminus\{0\}$. The \emph{normalized index} of a packet is $l/B$, where $B>0$ is the current scale. There are an integer $P\ge2$ and arbitrarily small strengths $\gamma>0$, which depend on $d$ and the band but not on $B$, with the following property. Take colors with pairwise disjoint index sets, one combined coefficient per angular index, moduli independent of $a$, and normalized indices in a compact subset of the interior of the band. Let $d_r$ be continuous functions on $\T$ such that $|d(l/B)-d_r(l\phi(u)\bmod1)|\le\omega$ on the support of every packet of color $r$. Then a neutral passage followed by one more passage gives colors with densities $p_r^+$ and
\begin{equation}\label{eq:signal}
 \sum_r\Big\|p_r^+-p_r\,\big(1+2\lambda\operatorname{Re}(d_r\,\overline{\ee(L\,\cdot)})\big)\Big\|_1\le2\gamma\omega\sum_r\|p_r\|_1+\varepsilon,
 \qquad \lambda=\gamma\,\frac{|(\Z/P\Z)^\times|}{P} .
\end{equation}
Here $\varepsilon>0$ is arbitrary, and the integer $L$ can be taken as large as desired. The displacements of the normalized indices and of the frequencies $l\phi(u)\bmod1$, the errors of the packets in $L^2$, and the errors of the map and its inverse in the smooth topology can all be made arbitrarily small. Disjoint index sets, moduli independent of $a$ and, when present, conjugate symmetry are retained.
\item \emph{Phase tests} \cite[Lemma 4.2]{O}. Take finitely many Laurent polynomials in $n$ variables whose coefficients are fixed integrable functions of $z$. If $L_1,\ldots,L_n$ are chosen successively large enough, then the integrals over $z$ of these polynomials at $\ee(L_1z),\ldots,\ee(L_nz)$ are as close as desired to their integrals over $z$ and independent uniformly distributed phases.
\end{enumerate}

\subsection{Prediction for several rows}
We divide the colors into finitely many \emph{rows}. The colors in row $j$ will later make up the $j$-th generator. We write $r\in j$ if the color $r$ belongs to row $j$.

\begin{lemma}\label{blocks}
Let $F_r$ be finitely many colors of a twist $S$ with good arc $I$, let $b_r$ be complex constants, called tags, and let $\epsilon>0$. Suppose that the index sets of the colors are pairwise disjoint, that in each color all packets with the same angular index are combined into one, and that the packet moduli are independent of $a$. Let the colors be partitioned into finitely many rows such that within each row the colors and tags occur in conjugate pairs: for each $r\in j$ there is $r^*\in j$, possibly equal to $r$, with $F_{r^*}=\overline{F_r}$ and $b_{r^*}=\overline{b_r}$. Write $p_r=p_{F_r}$ and $p_j^*=\sum_{r\in j}p_r$, and assume $\int p_j^*\le3/2$ for each row. Let $E_j\subset\T$ be symmetric measurable sets. Then there are another twist $S'$ and colors $F'_r$ with the same disjointness, modulus and conjugacy properties, with densities $p'_r$ for $S'$ and $(p_j^*)'=\sum_{r\in j}p'_r$, and bounded measurable functions $D_j$ on $\T$ such that
\begin{align*}
 \sum_r\|F'_r-F_r\|_2&<\epsilon,\\
 \int_{E_j}\sqrt{(p_j^*)'}&\ge\int_{E_j}\sqrt{p_j^*}-\epsilon,\qquad
 \int_{E_j^c}(p_j^*)'\le\int_{E_j^c}p_j^*+\epsilon,\\
 \sum_{r\in j}\int p'_r(z)\,|b_r-D_j(z)|^2\,dz&<\epsilon
\end{align*}
for every row $j$. The map $S'$ and its inverse can be taken arbitrarily close to $S$ and $S^{-1}$ in the smooth topology, and the good arc $I'$ of $S'$ can be taken with $|\T\setminus I'|$ arbitrarily small.
\end{lemma}

The last estimate says that one function $D_j$ of the frequency predicts the tag of every color in row $j$.

\begin{proof}
We modify the proof of \cite[Proposition 4.1]{O}. Omit zero colors. If all colors vanish, use a neutral passage and $D_j=0$. Divide all tags by a common constant to have $|b_r|\le1$, and restore it at the end with correspondingly smaller tolerances. Reserve a sufficiently small total transport error, so that each row has mass at most $2$ throughout.

\paragraph{The data of a block} The construction proceeds in blocks. At the start of a block, use the actual current densities. In row $j$ set $p=p_j^*$, $t_r=p_r/p$ and $\beta_j=\sum_{r\in j}t_rb_r$, setting the ratios to zero when $p=0$. Fix $0<\delta<1/100$. By smoothing with an even approximate identity choose a smooth $q_j$ of modulus at most one with $q_j(-z)=\overline{q_j(z)}$ and
\[
 \int\sqrt p\,|\beta_j-q_j|^2<\delta .
\]
For $r\in j$ put $a_r=b_r-q_j$. Here and below functions of frequency are evaluated modulo one.

We show that the tools of Section~\ref{sub:tools} give, to arbitrarily small summed $L^1$ error, output densities of the form
\begin{equation}\label{eq:model}
 p_r(z)Q_r(z),\qquad
 Q_r=\prod_{i=1}^n\big(1+2\lambda\operatorname{Re}(a_r(z)\overline{Z_i})\big),
 \quad Z_i=\ee(L_i z),\qquad
 \delta/2\le n\lambda^2\le\delta .
\end{equation}
Choose the integer $c$ of the passage lemma \cite[Lemma 2.1]{O} so that the bands $l(c+\phi(\T))$ for the different indices $l$ are disjoint and avoid zero. On disjoint neighborhoods of the compact bands of color $r\in j$, set $d(x)=b_r-q_j(x\bmod1)$, with smooth cutoffs away from these bands. This is one smooth function, compactly supported off zero, with $d(-x)=\overline{d(x)}$. Apply tool (ii) with band bounds enclosing all colors. The resulting modulus $P$ permits any sufficiently small strength $\gamma>0$, and gives $\lambda=\gamma|(\Z/P\Z)^\times|/P$. Take $4\lambda<1$ and $\lambda^2<\delta/2$, then $n=\lfloor\delta/\lambda^2\rfloor$.

Only now perform a neutral passage with this $c$ and a large integer $N$. This $N$ is the first angular scale: from here on tool (ii) is used with $B=N$, and later with the scales that the following passages produce. By \cite[Lemma 2.1]{O} the retained indices divided by $N$ lie close to the indicated bands. The new speed $1/N+J(a)/N^2$ makes the frequency arbitrarily close modulo one to the normalized index, since the function $J$ is fixed before $N$. Use $n$ successive pairs of passages from tool (ii). Their displacements can be made so small that $d$ at every retained normalized index agrees with $a_r$ at the corresponding frequency to arbitrary tolerance. This uses uniform continuity of the finitely many $q_j$, and it makes the number $\omega$ in \eqref{eq:signal} as small as needed. Thus the tool gives the successive factors displayed in \eqref{eq:model} with arbitrarily small errors, whose amplification is at most $2^n$. The frequencies $L_i$ are the last integers of these pairs and can exceed any successive lower bounds. All this preserves the hypotheses on the colors.

\paragraph{The cost in density} We give the estimates for one row. In the model take the $Z_i$ to be independent uniformly distributed phases, and write $\mathbb E$ for the expectation over them. At fixed $z$ with $p>0$ write $R=\sum_{r\in j}t_r Q_r$. Then $\mathbb E R=1$ and
\[
 \mathbb E(R-1)^2
 =\sum_{r,s\in j}t_rt_s\big[(1+2\lambda^2\operatorname{Re}(a_r\overline{a_s}))^n-1\big]
 \le 2\delta|\beta_j-q_j|^2+C\delta^2 .
\]
Indeed the terms of order at least two are bounded by $\sum_{h\ge2}(8\delta)^h/h!$. Since $\sqrt R\ge 1+(R-1)/2-(R-1)^2$, the expected loss in $\int_{E_j}\sqrt p$ is at most $C'\delta^2$. The expected mass off $E_j$ is unchanged.

\paragraph{The prediction} In each block the function $D=q_j+(n\lambda)^{-1}\sum_i Z_i$ serves as an estimate of the tags. Let $W_j$ be the sum of these functions from the previous $k$ blocks in the row, initially zero, and add the present $D$ to it. Under the probability density $Q_r$ on the phases, the phases are independent with means $\lambda a_r$. Thus $D$ has mean $b_r$ and variance at most $2/\delta$. The expected increase from $\sum_{r\in j}\int p_r|W_j-kb_r|^2$ to the same expression with $p_rQ_r,W_j+D,k+1$ is at most $4/\delta$.

\paragraph{From the model to the map} Use tool (iii) simultaneously on the polynomial lower bound for each square root weighted by $\ind_{E_j}\sqrt p$, on the mass off $E_j$ and on the squared errors. These are finite Laurent polynomials in the phases with integrable coefficients fixed before the neutral passage. This permits arbitrarily small errors when the independent phases are replaced by $Z_i=\ee(L_iz)$. By \eqref{eq:roots} and the fixed bound $|D|\le 1+1/\lambda$, passing from the model to the actual densities costs arbitrarily little further error. In particular the error from changing densities in the squared prediction error is bounded by the summed $L^1$ error times $(\|W_j\|_\infty+1+1/\lambda+k+1)^2$, which is fixed before the neutral passage. Take all additional errors together below $\delta^2$ per row and block.

Repeat with fresh centers $q_j$ for $K=\lceil\delta^{-3/2}\rceil$ blocks and use $D_j=W_j/K$ at the end. The total losses are $O(K\delta^2)$ and the squared prediction errors $O(1/(K\delta))$. Both tend to zero with $\delta$. The physical and smooth errors may be divided among the finitely many blocks and, within each, its now fixed number of passages. The last good arc can be chosen as asserted.
\end{proof}

\section{A stage with prescribed supports}\label{sec:stage}

Fix $m$ as in Theorem~\ref{main} and the sets $E_j=\{m\ge j\}$, for which we take symmetric representatives with $E_1=\T$. A set $E_j$ may be empty. Call a finite family $f_1,\ldots,f_s$ \emph{admissible} at the twist $S$ with good arc $I$ if the vectors are real, have spectral densities $\ind_{E_1},\ldots,\ind_{E_s}$, and use mutually disjoint finite sets of nonzero angular indices, with $L^2$ coefficients compactly supported in $I\times\T$.

At any twist we can append a row on unused indices. Indeed, for a sufficiently large $l>0$ with $\pm l$ unused, choose $[u_0,u_1]\subset I$ with $l(\phi(u_1)-\phi(u_0))=1$. Put the coefficient $\ind_{[u_0,u_1]}\sqrt{l\phi'/2}$ on both indices $\pm l$. This gives a real vector of spectral density one, as in \cite[Lemma 5.1]{O}; we call it \emph{flat}. Apply the multiplier $\ind_{E_{s+1}}$ to it.

\begin{lemma}\label{stage}
Let $f_1,\ldots,f_s$, $s\ge1$, be an admissible family at a twist $S$ with good arc $I$, let $h$ be a real smooth function on $\T^3$ with integral zero and $\|h\|_\infty\le1$, and let $\eta>0$. One can choose a new twist $S'$ and an admissible family $f'_1,\ldots,f'_s$ at $S'$, arbitrarily close to the old ones in the smooth topology on maps and inverses and in the $L^2$ topology on vectors, and Laurent polynomials $P_j$, such that
\[
 \left\|h-\sum_{j=1}^s P_j(U_{S'})f'_j\right\|_2
 <|\T\setminus I|^{1/2}+\eta .
\]
The good arc of $S'$ can have arbitrarily small complement.
\end{lemma}

\begin{proof}
We prepare smooth packets, tag them, apply Lemma~\ref{blocks}, and then restore the exact densities.

\paragraph{Preparation} Use the preparation in \cite[proof of Proposition 5.2]{O}. Here are the details for several rows. Write $h=h_\perp+h_1(u,a)+h_0(a)$ by subtracting first the mean of $h$ over $\theta$, and then the mean over $u$ of that mean. The last term has integral zero. Smoothly cutting $h_\perp$ to the good arc and truncating to finitely many nonzero angular modes costs at most $|\T\setminus I|^{1/2}$ plus arbitrarily little in $L^2$, since the mean square of $h_\perp$ over $\theta$ is at most one. Approximate the $f_j$ by smooth packets in their existing modes. Apply two neutral passages, preserving disjoint angular indices across the rows, and carrying the test packets as a separate, possibly overlapping list by \cite[Remark 2.5]{O}. In the first new coordinates $(u,a,\theta-H_1(u))$ append a finite nonconstant Fourier truncation of $h_1$ in $u$, cut off in the new good arc in $a$. In the second coordinates $(a,b,u-H_2(a))$ with $b=\theta-H_1(u)$ append the analogous angular truncation of $h_0$, cut off in $b$. Each truncation precedes the corresponding passage, so its cutoff loss is arbitrarily small, and the transported modes can be required to lie above all appended absolute indices. Thus we have packet sums $F_j$ and $\tilde h$ with
\begin{equation}\label{eq:prepared}
 \|F_j-f_j\|_2<\epsilon,\quad \|p_{F_j}-\ind_{E_j}\|_1<\epsilon,\quad
 \|\tilde h-h\|_2<|\T\setminus I|^{1/2}+\epsilon,\quad \|\tilde h\|_2\le 3,
\end{equation}
for any small $\epsilon>0$. For the density estimate use neutral transport and the bound \eqref{eq:density} at a fixed twist. We write $(\theta,u,a)$ again for the last coordinates.

\paragraph{Assigning the tags} Now work in coefficient space, with counting measure in the angular index and volume in $(u,a)$. Denote the coefficients of $F_j$ and $\tilde h$ by $A_j$ and $\Gamma$, respectively. The $A_j$ have disjoint supports. Fix a large number $M$ before taking $\epsilon$ small. Retain in row $j\ge2$ only the region
\[
 |A_j|>0,\qquad |\Gamma|\le M|A_j| .
\]
On that region put the tag $\Gamma/A_j$. In each row $j\ge2$ this deletes the part of $A_j$ where $|\Gamma|>M|A_j|$. Its squared norm is
\begin{equation}\label{eq:discard}
 \int_{\{|\Gamma|>M|A_j|\}}|A_j|^2\le\frac{\|\tilde h\|_2^2}{M^2}\le\frac9{M^2} .
\end{equation}
Crucially, deleting a part of the coefficient only decreases the spectral measure of $F_j$, so the mass off $E_j$ remains at most $\epsilon$.

Assign the complement of all retained regions to row one. There replace $A_1$ by $A_1+t\Gamma$ for a sufficiently small real $t$ such that this is nonzero almost everywhere where $\Gamma\ne0$. This holds for almost every $t$ by Fubini, as in \cite[(5.3)]{O}. The tag $\Gamma/(A_1+t\Gamma)$ recovers $\Gamma$, and it can be truncated to a bounded tag with arbitrarily small $L^2$ error in the tagged vector, by dominated convergence. Thus the discarded part of each old generator has norm at most $3/M$, and no mass of the test function need be lost there. Only row one may now have tags larger than $M$.

\paragraph{Smooth colors with constant tags} Approximate these data by finitely many disjoint smooth colors with constant tags, retaining the bound $M$ for $j\ge2$. Indeed, first replace the bounded tags by tags with finitely many values, without increasing the bounds on their absolute values. At each positive mode, restrict the finitely many disjoint measurable cells to disjoint compact subsets, losing arbitrarily little squared coefficient mass. Approximate the restricted coefficients by smooth functions supported in disjoint neighborhoods within the good arc. Reflect for negative modes. This approximates both the row vectors and the tagged sum arbitrarily accurately, since all tag bounds are now fixed. From here on the largest tag is a fixed number, possibly much larger than $M$. Only the approximation errors made after this point have to be small compared with it.

Two further neutral passages give disjoint angular index sets for all colors and moduli independent of $a$, as in \cite[proof of Proposition 5.2, separation by angular index]{O}. In detail, for a given mode $l$ the first stationary image $(l(c+\phi(u)),a)$ separates the compact cells by injectivity. Choose disjoint support neighborhoods, separating distinct old modes by $c$. At a shared output mode the retained $a$ supports are disjoint. The second stationary image separates those supports already in its first coordinate, since the new speed is strictly increasing there. Distinct intermediate indices are again separated by the choice of the integer $c$. The two neutral passages can preserve all color densities in $L^1$ and vectors in $L^2$ to any required accuracy.

\paragraph{Prediction} Apply Lemma~\ref{blocks}. Write $G_j=\sum_{r\in j}F'_r$ and $p_j=p_{G_j}$. For fixed $M$ all auxiliary errors can be made arbitrarily small, including those multiplied by the largest tag. In what follows $o(1)$ refers to this limit. In particular the hypothesis $\int p_j^*\le3/2$ holds. By \eqref{eq:density}, \eqref{eq:discard} and Lemma~\ref{blocks},
\begin{equation}\label{eq:rows}
 \|G_j-f_j\|_2\le\frac3M+o(1),\quad
 \int_{E_j}\sqrt{p_j}\ge |E_j|-O(M^{-1/2})-o(1),\quad
 \int_{E_j^c}p_j=o(1).
\end{equation}
For the middle inequality use \eqref{eq:roots} before Lemma~\ref{blocks}. The tagged sum $\sum_j\sum_{r\in j}b_rF'_r$ still approximates $h$ within $|\T\setminus I|^{1/2}+o(1)$. By orthogonality and the last estimate of Lemma~\ref{blocks} the same holds for $\sum_j D_j(U)G_j$, with $U$ the Koopman operator of the last twist. Project each $D_j$ with $j\ge2$ pointwise onto the closed disk of radius $M$. This can only decrease the distance to the tags of that row. Removing the frequencies outside $E_j$ from these functions $D_j$ now costs at most $M(\int_{E_j^c}p_j)^{1/2}=o(1)$ per row. The function $D_1$ needs no removal, since $E_1=\T$.

\paragraph{Restoring the densities} This last step follows \cite[(5.6)--(5.7)]{O}. Choose flat real vectors $v_j$ on disjoint pairs of modes unused by any $G_i$, by the construction above. Put
\[
 f'_j=\left(\frac{\ind_{E_j\cap\{p_j>0\}}}{\sqrt{p_j}}\right)(U)G_j
       +\ind_{E_j\cap\{p_j=0\}}(U)v_j ,
\]
taking the quotient as zero where $p_j=0$. This is an admissible family by the multiplier rule and symmetry. Moreover
\[
 \|f'_j-G_j\|_2^2=\|G_j\|_2^2+|E_j|-2\int_{E_j}\sqrt{p_j} .
\]
By \eqref{eq:rows} this is arbitrarily small if first $M$ is chosen large and then the auxiliary errors small. The retained prediction in row $j$ is $(\ind_{E_j}D_j\sqrt{p_j})(U)f'_j$. It can be approximated by Laurent polynomials in $U$ applied to $f'_j$, since trigonometric polynomials are dense in $L^2(E_j)$. This proves the lemma.
\end{proof}

\section{Proof of Theorem~\ref{main}}

Begin with any twist whose function $\phi$ is increasing on an open arc, and with one flat row. At stage $s$ apply Lemma~\ref{stage} to $s$ rows with $\eta=2^{-s}$, leaving a good arc whose complement has length less than $2^{-2s}$. As tests $h$ use the real sines and cosines of nonzero frequencies on $\T^3$, each infinitely often. Append one row on fresh modes after each stage.

\paragraph{The limit} As in \cite[proof of Theorem 1.1]{O} we choose the stages so close to each other that everything converges. Take the product of the space of smooth volume-preserving diffeomorphisms, with the smooth topology on maps and inverses, and of countably many copies of real $L^2$, one for each row. This topology has a complete metric: the pairs $(T,T^{-1})$ form a closed set of pairs of smooth maps, since the two composition identities and volume preservation are closed conditions, and on the product we use the usual countable product metric. For fixed polynomials, each finite approximation with a strict tolerance is an open condition. This follows from the strong convergence of fixed iterates of the Koopman operators under uniform convergence of maps and inverses \cite[(5.8)]{O}, first on continuous functions and then by density. After each stage take a closed ball of radius at most $2^{-s}$ for the map and the first $s$ vectors, centered at the new data, inside this open condition and all earlier open balls. Require the subsequent step to stay in the interiors. Appending a row is not restricted by the previous balls. Use maximum metrics on the finite products, so that projections are contractions. Then completeness gives a limit in every fixed finite projection, that is, a diffeomorphism $T$ and a vector for each row. The retained estimates make the joint cyclic span of these vectors dense in $L^2_0(\T^3)$.

\paragraph{The spectrum of the limit} All inner products between translates pass to the limit, for each pair of rows and fixed integer exponents. Consequently distinct rows generate orthogonal cyclic spaces, and row $j$ has spectral density $\ind_{E_j}$. Sending Laurent polynomials on $E_j$ to their evaluations on row $j$ gives the claimed unitary equivalence. Every matrix coefficient on $L^2_0(\T^3)$ tends to zero by the Riemann--Lebesgue lemma, first for finitely many rows and then by density. Hence $T$ is mixing. This proves Theorem~\ref{main}.\qed

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}